\documentclass[11pt,a4paper]{article}
\usepackage[margin=29mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\IfFileExists{microtype.sty}{\usepackage{microtype}}{}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\evr}{\operatorname{evr}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\vol}[1]{\lvert #1\rvert}
\hypersetup{pdfauthor={Siyuan Li},pdftitle={External volume ratios of subspaces of spaces with a symmetric basis}}
\title{External volume ratios of subspaces\\ of spaces with a symmetric basis}
\author{Siyuan Li}
\date{}
\begin{document}
\maketitle
\vspace{-2em}
\begin{abstract}
Among real normed spaces $E$ of dimension at most $n$ with a
$1$-symmetric basis and their $k$-dimensional subspaces $X$, the supremum of
$\evr(X)/\evr(E)$ has order
$\min\{\sqrt{k},\sqrt{n/k}\}$. For each $n$, a single space realizes
this order on its coordinate subspaces for every $k$. Its unit ball
contains the cube and the points $\pm\sqrt n\,e_i$, while controlling
the sum of the absolute coordinates on every subset of indices.
This gives a characterization of all correction factors in Naor's
Question~91 up to universal constants. The proof includes an elementary
covering argument for the volume of a central section of the cube.
\end{abstract}

\section{The comparison problem}

For a real normed space $Y$ of dimension $d\ge1$, let $B_Y$ be its
closed unit ball and $L_Y$ an ellipsoid of least volume containing it.
The external volume ratio is
\[
  \evr(Y)=\left(\frac{\vol{L_Y}_d}{\vol{B_Y}_d}\right)^{1/d}.
\]
Here $\vol{\cdot}_d$ denotes Lebesgue volume in any linear coordinates
on $Y$. A change of coordinates sends enclosing ellipsoids to enclosing
ellipsoids and multiplies both volumes by the same factor.
A basis is $1$-symmetric if all permutations and independent sign
changes of the coefficients preserve the norm.

For integers $1\le k\le n$, consider all pairs $X\subseteq E$ where
$E$ is real with a $1$-symmetric basis, $m=\dim E\le n$, and $X$ is a
$k$-dimensional linear subspace with the inherited norm.
Naor \cite[Question~91]{Naor} asks, up to universal constant factors,
which functions $A\colon[1,\infty)\to[1,\infty)$ satisfy
\begin{equation}\label{literal}
  \evr(X) A(k)\le \evr(E) A(n)
\end{equation}
throughout this range. Only integer values matter.
Naor's Proposition~90 bounds $\evr(X)/\evr(E)$ by a universal
multiple of $\sqrt{m/k}$. The discussion following the question uses
subspaces of the cube to derive iterated logarithmic necessary bounds
on $A$ \cite[(133)--(135)]{Naor}.

Write
\[
  M(k,n)=\sup_{X\subseteq E}\frac{\evr(X)}{\evr(E)},\qquad
  h(k,n)=\min\{\sqrt{k},\sqrt{n/k}\},
\]
with the supremum over the pairs just specified.
\begin{theorem}\label{main}
For every $1\le k\le n$,
\[
 e^{-2}h(k,n)\le M(k,n)\le U h(k,n),
 \qquad U=\max\{8,e^7\}.
\]
For fixed $n$ the lower bound holds simultaneously for all $k$
on the first $k$ coordinates of a single $n$-dimensional space $E_n$
with $\evr(E_n)\le e$.
\end{theorem}

Thus for $k\le\sqrt n$ a coordinate subspace can already have external
volume ratio of order $\sqrt k$ with bounded ambient ratio. For
$k\ge\sqrt n$ the same example attains the order in Proposition~90.
We prove both bounds directly.

\begin{corollary}\label{criterion}
Let $C(A)$ be the least multiplier on the right of \eqref{literal}
that works for every pair and all dimensions, allowing $+\infty$.
Set
\[
 D(A)=\sup_{1\le k\le n} h(k,n)\frac{A(k)}{A(n)},
\]
where here and below dimension indices are integers. Then
\begin{equation}\label{constants}
 e^{-2}D(A)\le C(A)\le U D(A).
\end{equation}
In particular, the full numerical test is that
$h(k,n)A(k)\le D A(n)$ for every $k\le n$ with a single finite $D$.
\end{corollary}
\begin{proof}
Take the supremum of $M(k,n)A(k)/A(n)$ in Theorem~\ref{main}.
\end{proof}

The constants in \eqref{constants} are independent of $A$ as well as
the dimensions. Thus a common bound on $D(A)$ gives a common bound on
the comparison multiplier, and conversely. This convention agrees with
Naor's observation immediately after Question~91 that every
$A(n)\asymp\sqrt n$ works. Indeed, if $a\sqrt n\le A(n)\le b\sqrt n$
for all integers $n$ with $0<a\le b$, then $D(A)\le b/a$.

For the literal coefficient one in \eqref{literal}, a necessary
condition and a sufficient condition are, respectively,
\begin{align*}
 \max\{1,e^{-2}h(k,n)\} A(k)&\le A(n) &&(k<n),\\
 U h(k,n) A(k)&\le A(n) &&(k<n).
\end{align*}
Indeed, $M(k,k)=1$, and $M(k,n)\ge1$ by taking
$X=E=\ell_2^k$ even when $k<n$. These bounds locate the required
pairwise thresholds within a universal factor. An exact test with
coefficient one is sensitive to the representative of a function.
For example, set $A(t)=\sqrt t$ except for $A(2)=100$. Then $D(A)$
is finite, but \eqref{literal} fails at $(k,n)=(2,3)$ with
$X=E=\ell_2^2$. Multiplying $A$ by a constant leaves this failure
unchanged.

\section{Ellipsoids and volume estimates}

Let $B_p^d$ denote the unit ball of $\ell_p^d$, and write
$Q_d=[-1,1]^d$. For $s>0$ we will use
\begin{equation}\label{basic}
  \frac{2s}{\sqrt d}\le \vol{sB_2^d}_d^{1/d}
     \le \frac{2es}{\sqrt d},
 \qquad
  \vol{sB_1^d}_d^{1/d}\le \frac{2es}{d}.
\end{equation}
Indeed, $(s/\sqrt d)Q_d\subseteq sB_2^d\subseteq s\sqrt d\,B_1^d$.
The function $\exp(d-d\norm{x}_1/s)$ majorizes the indicator of
$sB_1^d$, and its integral on $\R^d$ is $e^d(2s/d)^d$ by factoring
over the coordinates.

For an origin-symmetric convex body $K$ we can restrict attention to
centered enclosing ellipsoids. If $\norm{T(x-a)}_2\le1$ on $K$ for
an invertible $T$, averaging the squared inequalities at $x$ and $-x$
gives $\norm{Tx}_2^2+\norm{Ta}_2^2\le1$. Centering therefore preserves
containment and volume. The minimum volume exists since the matrices
$T$ with $TK\subseteq B_2^d$ form a compact set when singular matrices
are allowed. Indeed, $K$ contains a ball about zero, so this closed set
is bounded, and a small positive multiple of the identity is feasible.
A maximizer of $\vol{\det T}$ is thus invertible and minimizes
$\vol{T^{-1}B_2^d}_d=\vol{B_2^d}_d/\vol{\det T}$.

\begin{lemma}\label{orbit}
If an origin-symmetric convex body $K\subseteq\R^d$ is invariant
under signed permutations and
$R=\max_{x\in K}\norm{x}_2$, then $R B_2^d$ is a least-volume
ellipsoid containing $K$.
\end{lemma}
\begin{proof}
Take $x\in K$ of length $R$ and $T$ with $TK\subseteq B_2^d$.
Average $\norm{Tgx}_2^2\le1$ over signed permutations $g$.
The signs cancel the cross terms, and the permutations give mean
square $R^2/d$ in each coordinate. Hence
\[
  \frac{R^2}{d}\sum_{i=1}^d\norm{Te_i}_2^2\le1,\qquad
  \vol{\det T}\le\prod_{i=1}^d\norm{Te_i}_2
        \le R^{-d}.
\]
The determinant bound follows by multiplying successive orthogonal
heights and then applying the arithmetic-geometric mean inequality
to the squared lengths. Equality is attained by $T=R^{-1}I$.
\end{proof}

\section{One example for all subspace dimensions}

The cube ensures a large ambient volume. The coordinate points at
distance $\sqrt n$ keep the radius of every coordinate section as
large as the ambient radius. To make each section small in volume,
we impose the strongest bound on each coordinate sum that preserves
both sets of points.

Write $[j]=\{1,\ldots,j\}$. Define $E_n$ on $\R^n$ by
\begin{equation}\label{norm}
 \norm{x}_{E_n}=
 \max\left\{\frac{\norm{x}_2}{\sqrt n},\quad
  \max_{I\subseteq[n]}
    \frac{\sum_{i\in I}|x_i|}{\max\{|I|,\sqrt n\}}\right\}.
\end{equation}
The maximum of these seminorms is a norm by the Euclidean term.
Permutations permute the subset constraints and signs preserve each
of them, so the basis is $1$-symmetric. Direct substitution gives
\[
 Q_n\cup\{\pm\sqrt n\,e_i: i\in[n]\}
       \subseteq B_{E_n}\subseteq\sqrt n B_2^n.
\]
In particular \eqref{basic} gives $\evr(E_n)\le 2e/2=e$.

Identify the first $k$ coordinates with $\R^k$ by appending zeros,
and call the resulting subspace $X_k$. Its unit ball is invariant
under signed permutations of those $k$ coordinates and still has
Euclidean radius $\sqrt n$. By Lemma~\ref{orbit} we can take
$L_{X_k}=\sqrt n B_2^k$. Meanwhile the constraint $I=[k]$ gives
$B_{X_k}\subseteq\max\{k,\sqrt n\} B_1^k$. Applying \eqref{basic},
\[
  \evr(X_k)\ge
    \frac{2\sqrt{n/k}}{2e\max\{k,\sqrt n\}/k}
      =e^{-1} h(k,n).
\]
Dividing by $\evr(E_n)$ proves the lower bound of Theorem~\ref{main}.

\section{Two upper bounds}

\subsection{A bound in terms of the subspace dimension}

\begin{lemma}\label{axis}
Every real $k$-dimensional normed space $Y$ satisfies
$\evr(Y)\le 8\sqrt k$.
\end{lemma}
\begin{proof}
Put $K=B_Y$ in coordinates where $B_2^k$ is a least-volume enclosing
ellipsoid. Then $SK\subseteq B_2^k$ implies $\vol{\det S}\le1$.
Let $r=1/(8\sqrt k)$ and $b=1+1/k$. Suppose that a unit vector $u$
satisfies $|\langle u,x\rangle|\le r$ on $K$. For
$Sx=b^{-1}(x+7\langle u,x\rangle u)$ we have
\[
 b^2\norm{Sx}_2^2
 =\norm{x}_2^2+63\langle u,x\rangle^2
 \le 1+\frac{63}{64k}\le b^2
 \qquad(x\in K).
\]
But $S$ has eigenvalue $8/b$ on $\R u$ and acts by $1/b$ on its
orthogonal complement, so $\det S=8/b^k\ge8/e>1$.

Consequently $rB_2^k\subseteq K$. Indeed, for $y\in rB_2^k\setminus K$
let $z$ be a closest point of $K$ to $y$. Differentiating squared
distance along the segment from $z$ to $x\in K$ at its initial point
gives $\langle y-z,x-z\rangle\le0$. Thus
$u=(y-z)/\norm{y-z}_2$ satisfies
$\langle u,x\rangle\le\langle u,z\rangle<\langle u,y\rangle\le r$
on $K$. Symmetry would give the excluded two-sided bound. The volume
comparison now gives $\evr(Y)\le1/r$.
\end{proof}

\subsection{A covering estimate for cube sections}

The sharp inequality of Vaaler \cite[Corollary, p.~544]{Vaaler}
gives the following estimate with $2$ in place of $2e^{-5}$.
For completeness we prove the version we need by counting translates.

\begin{lemma}\label{section}
Suppose $T\colon\R^k\to\R^m$ has orthonormal columns. Then
\[
 P=\{y\in\R^k:\norm{Ty}_\infty\le1\}
 \quad\text{satisfies}\quad
 \vol{P}_k^{1/k}\ge 2e^{-5}.
\]
\end{lemma}
\begin{proof}
Denote the rows of $T$ by $v_i\in\R^k$, so $(Ty)_i=\langle v_i,y\rangle$.
Set $q_i=\norm{v_i}_2^2+1/m$. Summing the squared column lengths
gives $\sum_{i=1}^m q_i=k+1\le2k$. For $z\in\Z^m$ write
\[
 c(z)=\sum_{i=1}^m\frac{|z_i|}{q_i},\qquad
 a(z)=\sum_{i=1}^m\frac{z_i v_i}{q_i},\qquad
 F=\{z\in\Z^m:c(z)\le k\}.
\]
The set $F$ is finite since $|z_i|\le k q_i$ on $F$. Summing a
geometric series in each coordinate yields
\begin{align*}
 e^{-k}\#F
 &\le\sum_{z\in\Z^m}e^{-c(z)}
  =\prod_{i=1}^m\left(1+\frac{2}{e^{1/q_i}-1}\right)\\
 &\le\prod_{i=1}^m(1+2q_i)
 \le\exp\left(2\sum_{i=1}^m q_i\right)\le e^{4k}.
\end{align*}

Fix $x\in Q_k$ and minimize
$\norm{x-a(z)}_2^2+c(z)$ over $F$. This is a global minimum over
$\Z^m$, since the value at zero is at most $k$ and all values
outside $F$ exceed $k$. Put $y=x-a(z)$ at a minimizer.
If $|\langle v_i,y\rangle|>1$, take $s=\operatorname{sign}\langle v_i,y\rangle$
and put $z'=z+s e_i$. Then $c(z')-c(z)\le1/q_i$,
whereas
\begin{align*}
 \norm{x-a(z')}_2^2-\norm{y}_2^2
 &= -\frac{2|\langle v_i,y\rangle|}{q_i}
        +\frac{\norm{v_i}_2^2}{q_i^2}
 < -\frac1{q_i}.
\end{align*}
This contradicts minimality. Hence $y\in P$ and
$Q_k\subseteq\bigcup_{z\in F}(a(z)+P)$.
The set $P$ is closed and bounded because
$\norm{y}_2=\norm{Ty}_2\le\sqrt m$ on $P$. Taking volumes gives
$2^k\le\#F\,\vol{P}_k\le e^{5k}\vol{P}_k$.
\end{proof}

\subsection{The ambient dimension}

Choose coordinates from a $1$-symmetric basis of $E$. Rescale the
unit ball $K=B_E$ so that $\max_{x\in K}\norm{x}_1=m$. This common
dilation of the body and its sections preserves both volume ratios.
Take a maximizing point, change its coordinates to their absolute
values and average over permutations. By convexity the resulting
point $(1,\ldots,1)$ belongs to $K$. Taking all sign changes and
their convex hull gives
\[
 Q_m\subseteq K\subseteq mB_1^m.
\]
Let $R=\max_{x\in K}\norm{x}_2$. By Lemma~\ref{orbit} and
\eqref{basic},
\[
 \evr(E)=\frac{\vol{R B_2^m}_m^{1/m}}{\vol{K}_m^{1/m}}
    \ge \frac{2R/\sqrt m}{2e}=\frac{R}{e\sqrt m}.
\]
Parametrize $X$ by an orthonormal basis, with column matrix $T$.
In these coordinates its unit ball is $\{y:Ty\in K\}$, which
contains $P$ from Lemma~\ref{section} and lies in $R B_2^k$.
Consequently
\[
 \evr(X)\le \frac{2eR/\sqrt k}{2e^{-5}}
        =\frac{e^6 R}{\sqrt k},
 \qquad
 \frac{\evr(X)}{\evr(E)}\le e^7\sqrt{\frac{m}{k}}.
\]

By Lemma~\ref{axis} and $\evr(E)\ge1$ the same quotient is at most
$8\sqrt{k}$. Taking the better bound and using $m\le n$ proves
Theorem~\ref{main}.

\section{A local test and examples}

\begin{corollary}\label{local}
For any $A\colon[1,\infty)\to[1,\infty)$ the comparison multiplier
$C(A)$ is finite if and only if there exists $B\ge1$ such that
\begin{equation}\label{window}
 \frac{A(k)}{\sqrt k}\le B\,\frac{A(n)}{\sqrt n}
 \qquad (k\le n\le k^2).
\end{equation}
\end{corollary}
\begin{proof}
On this interval $h(k,n)=\sqrt{n/k}$, so $D(A)$ suffices as $B$
when $C(A)$ is finite. Conversely, suppose \eqref{window} holds.
Take $k\ge K=\max\{2,\lceil B\rceil\}$ and $n>k^2$. In the sequence
$t_0=k$, $t_{j+1}=t_j^2$, choose $j\ge1$ with
$t_j\le n<t_{j+1}$. The first step gives
$A(t_1)\ge\sqrt k\,A(k)/B$. Each subsequent full step from $t_i$
to $t_{i+1}$, $i\ge1$, multiplies $A$ by at least
$\sqrt{t_i}/B\ge k/B\ge1$. The last interval gives
$A(n)\ge A(t_j)/B$, hence
$A(n)\ge\sqrt{k}\,A(k)/B^2$. For smaller $k$ we use $A(n)\ge1$.
Altogether
\[
 D(A)\le\max\left\{B^2,\ \max_{1\le k<K}\sqrt{k}\,A(k)\right\}.
\]
Corollary~\ref{criterion} completes the proof.
\end{proof}

The local test decides finiteness for each function. It cannot
control the global multiplier in terms of $B$ alone. Setting $A(1)=M$
and $A(t)=\sqrt t$ for $t>1$ gives $B=1$ for every $M\ge1$, yet
$C(A)\ge M/\sqrt 2$ by taking $X=E=\R$ and $n=2$.

For the powers $A(t)=t^\alpha$ with $\alpha\ge0$, the comparison up
to a constant holds exactly for $\alpha\ge1/2$. In this range
$D(A)=1$. Otherwise $n=k^2$ in \eqref{window} requires
$B\ge k^{1/2-\alpha}$ for every $k$.
The borderline power admits logarithmic losses. For instance,
\[
 A(t)=\frac{\sqrt t}{1+\log\sqrt t}
\]
takes values at least one since $1+\log s\le s$ for $s\ge1$.
It satisfies \eqref{window} with $B=2$ because
$\log\sqrt n\le 2\log\sqrt k$ throughout that interval.

In fact this example has $D(A)\le2$. The function
$s\mapsto s/(1+\log s)$ is nondecreasing for $s\ge1$ by
differentiation. For $n>k^2$ we may therefore replace $A(n)$ in the
denominator by $A(k^2)$ to get an upper bound, while
$h(k,n)=h(k,k^2)$.

\subsection{What the literal inequality forces}

Even passing to pointwise equivalent functions can leave a gap between
the two comparison conventions. To see this, we refine the volume
estimate for the example in \eqref{norm} over a shorter interval of
dimensions. Write $b_j=\vol{B_2^j}_j^{1/j}$.

\begin{lemma}\label{strict}
There is a universal $c>0$ such that every $A$ satisfying
\eqref{literal} with coefficient one obeys
\[
 \frac{A(n)}{\sqrt n}\ge c\,\frac{A(k)}{\sqrt k}
 \qquad(1\le k\le n).
\]
\end{lemma}
\begin{proof}
For $x\in B_{X_k}$ in the space $E_n$ of \eqref{norm}, use
$I=\{i\in[k]:|x_i|>1\}$. With $u_+=\max\{0,u\}$ this gives
\[
 \sum_{i=1}^k(|x_i|-1)_+
 \le \max\{|I|,\sqrt n\}-|I|\le\sqrt n.
\]
For $t>0$, integration of the exponential majorant yields
\[
 \vol{B_{X_k}}_k^{1/k}
 \le e^{t\sqrt n/k}\int_{\R} e^{-t(|u|-1)_+}\,du
 =2e^{t\sqrt n/k}(1+1/t).
\]
If $k\le n\le k^{3/2}$, take $t=\sqrt{k/\sqrt n}$. Then
$t\sqrt n/k=1/t\le k^{-1/8}$, giving an upper bound
$2\exp(2k^{-1/8})$. Both enclosing balls have radius $\sqrt n$ by
Lemma~\ref{orbit}, while $\vol{B_{E_n}}_n^{1/n}\ge2$.
Consequently \eqref{literal} implies
\begin{equation}\label{step}
 \frac{A(n)}{A(k)}
 \ge \frac{\evr(X_k)}{\evr(E_n)}
 \ge \frac{b_k}{b_n}\exp(-2k^{-1/8})
 \qquad(k\le n\le k^{3/2}).
\end{equation}

For arbitrary $n\ge k\ge4$, start with $k_0=k$ and iterate
$k_{i+1}=\min\{n,\lfloor k_i^{3/2}\rfloor\}$ until $k_\ell=n$.
Every step before the last at least doubles the index, so
$k_i\ge 2^i k$ for $0\le i<\ell$. Multiplying \eqref{step} gives
\[
 \frac{A(n)}{A(k)}
 \ge\frac{b_k}{b_n}\exp\left(-2\sum_{i=0}^{\ell-1}k_i^{-1/8}\right)
 \ge \frac1e\sqrt{\frac nk}
      \exp\left(-\frac{2}{1-2^{-1/8}}\right),
\]
using \eqref{basic} at the two endpoints.
For $k<4\le n$ start at $4$ and use $A(4)\ge A(k)$, which follows
by taking $X=E=\ell_2^k$ in \eqref{literal}. This costs at most a
factor of two. For $n<4$ monotonicity alone suffices.
\end{proof}

In particular, every function satisfying the literal comparison grows
at least as fast as a positive multiple of $\sqrt n$ on the integers.
The example $\sqrt t/(1+\log\sqrt t)$ is $o(\sqrt t)$, so no function
pointwise comparable to it can satisfy \eqref{literal} with coefficient
one.

\paragraph{AI disclosure.}
Siyuan Li set the research goals and acceptance criteria.
OpenAI Codex with GPT models developed the proofs and drafted the
manuscript. No independent human peer review is claimed.

\end{document}